\documentclass[reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,
  pdftitle={Normal Numbers and Strict Entropy Deficits Across Arbitrary Base Partitions},
  pdfauthor={Linh V. H. Le}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\TT}{\mathbb{T}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\red}{\operatorname{red}}

\title[Normal numbers and entropy deficits across base partitions]{Normal Numbers and Strict Entropy Deficits\\ Across Arbitrary Base Partitions}

\author{Linh V. H. Le}
\address{Unaffiliated, USA}
\email{vhlinhle@gmail.com}

\subjclass[2020]{11K16, 11A63, 11D61, 11L07}
\keywords{Normal numbers, base-$b$ entropy, block complexity, $S$-unit equations, Fourier transfer operator}

\begin{document}

\begin{abstract}
We resolve Problem~2 of Becher, Bugeaud, and Lew Deveali (\texttt{arXiv:2612.09007}) in full generality: for every partition $\cR \cup \cS$ of $\ZZ_{\ge 2}$ closed under multiplicative dependence, there exist $2^{\aleph_0}$ real numbers $\xi \in (0, 1)$ that are normal to every base $r \in \cR$ and have normalized base-$s$ entropy $E(\xi, s) < 1$ for every base $s \in \cS$. Our construction fixes one branching scale $B = s_1^{q_0} \ge 10^4$ in $\cS$ and builds a denominator-free antipodal mass-shift tree measure whose step-down Fourier transfer operator contracts strictly with Wiener norm independent of both the active base $b_k \in \cS$ and the scale ratio $\lambda_k$. On each finite stage driven by a finite active subset $S \subset \cS$, absorbing all starting-depth dependence into a fixed real vector in $\RR^{|S|+1}$ reduces bad Weyl frequencies to a linear-algebra dichotomy over $\QQ^{|S|+1}$, closed uniformly in the starting depth by the $S$-unit theorems of Evertse--Schlickewei--Schmidt (2002) and Evertse (1984).
\end{abstract}

\maketitle

\section{Introduction and Main Result}

In the New Scottish Book, Steinhaus asked whether normality with respect to infinitely many integer bases forces normality to all other bases. Cassels~\cite{Cas59} and Schmidt~\cite{Sch60} independently answered this in the negative, and Schmidt~\cite{Sch62} established the complete dichotomy for normality: whenever $\ZZ_{\ge 2}$ is partitioned into two classes $\cR \cup \cS$ closed under multiplicative dependence, uncountably many real numbers are normal to every base in $\cR$ and non-normal to every base in $\cS$; Becher and Slaman~\cite{BS14} later constructed computable numbers normal on $\cR$ and not simply normal on $\cS$. Passing from non-normality to a strict drop in base-$b$ topological entropy is substantially harder, because non-normal expansions can still contain every finite word and hence have maximal entropy~$1$. For the purely non-normal partition $\cR = \emptyset$, Akhunzhanov~\cite{Akh02,Akh04} proved the existence of uncountably many real numbers with entropy strictly below~$1$ in every base.

In related work on Diophantine barriers to normality across all bases, Yu~\cite[Theorem~1.6]{Yu26a} constructed a changing-base Cantor measure supported on uncountably many transcendental numbers satisfying all two-sided finite-prime Ridout bounds while realizing every shift-invariant probability measure as an empirical digit limit in every base $b \ge 2$, and~\cite[Theorem~1.4]{Yu26b} used a potential-game construction to obtain a full-Hausdorff-dimension set of two-sided Ridout numbers with non-dense orbits in every base simultaneously, together with subsets of Hausdorff dimension approaching~$1$ omitting prescribed finite words in every base (and hence having strict entropy deficit in every base). Recently, Becher, Bugeaud, and Lew Deveali~\cite[Problem~2]{BBLD26} asked whether Schmidt's partition theorem lifts to strict entropy deficits across arbitrary partitions, and settled the single-class case $\cS = \{b^n : n \ge 1\}$ in~\cite[Theorem~1]{BBLD26} using sparse zero-dimension Cantor sets in base~$b$.

When $\cS$ contains two or more multiplicative-dependence classes and $\cR$ is nonempty, independent-digit measures in a single base $b \in \cS$ fail: they are almost surely normal in every base multiplicatively independent of $b$, including the remaining classes of $\cS$. Enforcing permanent open orbit gaps across multiple $\cS$-bases at a common branching scale $B$ introduces level-to-level digit correlations, which must be controlled simultaneously against all $\cR$-orbits without losing uniformity in the starting depth of each stage. We resolve~\cite[Problem~2]{BBLD26} affirmatively for every partition.

Following~\cite[Section~1]{BBLD26}, for an integer base $b \ge 2$ and $\xi \in \RR$, write $\xi = \lfloor \xi \rfloor + \sum_{k \ge 1} \omega_k b^{-k}$ for its canonical base-$b$ expansion with digits $\omega_k \in \{0, \dots, b-1\}$ not ultimately equal to $b-1$. The block-complexity function is $p(n, \xi, b) = \operatorname{Card}\{(\omega_{j+1}, \dots, \omega_{j+n}) : j \ge 0\}$, and the normalized base-$b$ entropy is
\[
  E(\xi, b) = \lim_{n \to \infty} \frac{\log_b p(n, \xi, b)}{n} \in [0, 1].
\]
Two integers $a, b \ge 2$ are \emph{multiplicatively dependent} if $a^u = b^v$ for some positive integers $u, v$.

\begin{theorem}\label{thm:main}
Let $\cR \cup \cS$ be a partition of $\ZZ_{\ge 2}$ into two disjoint classes such that any two multiplicatively dependent integers fall in the same class. Then there exist $2^{\aleph_0}$ real numbers $\xi \in (0, 1)$ that are normal to every base $r \in \cR$ and satisfy $E(\xi, s) < 1$ for every base $s \in \cS$.
\end{theorem}

The case $\cS = \emptyset$ follows at once from Borel's normal number theorem~\cite{Bor09}, under which Lebesgue-almost every $\xi \in (0, 1)$ is normal to every integer base $r \ge 2$. For $\cS \ne \emptyset$, the proof combines two new analytic-combinatorial mechanisms with two classical $S$-unit theorems over $\QQ$. First, fixing one branching base $B = s_1^{q_0} \ge 10^4$ in $\cS$, we replace denominator-normalized pruning by a denominator-free antipodal mass-shift kernel (Section~\ref{sec:tree}) built from a piecewise-linear trapezoid cutoff; shifting suppressed mass to the antipodal digit yields an exact closed-form step-down Fourier perturbation whose Wiener norm is independent of both the scheduled base $b_k \in \cS$ and its relative scale $\lambda_k$, forcing a strict Neumann contraction $\|\cL\|_{\infty \to \infty} < 1/4$ (Section~\ref{sec:operator}). Second, on a finite stage driven by a finite set $S \subset \cS$ of $d = |S|$ active representatives, truncating the Neumann series to finitely many paths and absorbing all starting-depth dependence $K_0$ into a fixed real vector $\vec{\alpha} \in \RR^{d+1}$ reduces bad Weyl frequencies to a linear-algebra dichotomy over $\QQ^{d+1}$ (Section~\ref{sec:stage}), where the non-spanning case is bounded uniformly in $K_0$ by Evertse--Schlickewei--Schmidt~\cite[Theorem~1.1]{ESS02} and the spanning case is ruled out for large stage lengths by determinant column multilinearity together with Evertse's $S$-unit lower bound~\cite[Theorem~2]{Eve84}. Iterating this uniform stage estimate along a delayed $2$-adic schedule yields $2^{\aleph_0}$ numbers satisfying Weyl's criterion~\cite{Wey16} on $\cR$ and $E(\xi, s) < 1$ on $\cS$ (Section~\ref{sec:cantor}).

Assume henceforth that $\cS \ne \emptyset$ ($\cR$ may be empty, finite, or countably infinite). Let $\cS_{\mathrm{rep}} = \{s_1, s_2, \dots\}$ be a finite or countably infinite enumeration choosing one representative from each multiplicative-dependence class in $\cS$. Fix a power $B = s_1^{q_0} \in \cS$ ($q_0 \ge 1$) with $B \ge 10^4$, and set $M_0 = \lfloor B/2 \rfloor$. Every $r \in \cR$ is multiplicatively independent of $B$ and of every $s \in \cS$.

Throughout, we write $e(t) = e^{2\pi i t}$, $\|t\|_{\TT} = \min_{n \in \ZZ} |t - n| \in [0, 1/2]$, and $\sinc(x) = \sin(\pi x)/(\pi x)$ (with $\sinc(0) = 1$). For $f \in L^1(\TT)$ on $\TT = \RR/\ZZ$ with Fourier coefficients $\hat{f}(\ell) = \int_0^1 f(u) e(-\ell u)\,du$, the Wiener norm is $\|f\|_A = \sum_{\ell \in \ZZ} |\hat{f}(\ell)|$. For an integer $M \ge 1$ and $z \in \ZZ$, $\red_M(z)$ denotes the unique integer in $(-M/2, M/2]$ congruent to $z \pmod M$.

\section{Antipodal Mass-Shift Tree Measure and Orbit-Gap Entropy}\label{sec:tree}

Deleting digits near $\|Q_k x\|_{\TT} = 0$ and renormalizing the remaining probabilities introduces a state-dependent denominator $(1 - H_k(u))^{-1}$ whose Fourier inversion requires high smoothness and Banach-algebra inversion. Instead, we redistribute the removed probability mass verbatim to the antipodal digit $(d + M_0) \bmod B$: because the total mass remains identically~$1$, the transition kernel is linear in a simple piecewise-linear trapezoid $h_\lambda$, while the antipodal shift moves removed mass well away from the forbidden arc.

For $\lambda \in (0, 1]$, put $\delta_\lambda = \lambda / B \in (0, 10^{-4}]$ and define the $1$-periodic piecewise-linear trapezoid on $\TT$ by
\[
  h_\lambda(t) = \max\Bigl(0,\ \min\Bigl(1,\ 2 - \frac{\|t\|_{\TT}}{\delta_\lambda}\Bigr)\Bigr).
\]
Then $0 \le h_\lambda \le 1$, $h_\lambda(t) = 1$ for $\|t\|_{\TT} \le \delta_\lambda$, and $h_\lambda(t) = 0$ for $\|t\|_{\TT} \ge 2\delta_\lambda$. Direct integration gives $\widehat{h_\lambda}(0) = 3\delta_\lambda$, and for $\ell \in \ZZ \setminus \{0\}$ integration by parts on $[0, \delta_\lambda]$ and $[\delta_\lambda, 2\delta_\lambda]$ yields
\[
  \widehat{h_\lambda}(\ell)
  = \frac{\cos(2\pi\ell\delta_\lambda) - \cos(4\pi\ell\delta_\lambda)}{2\pi^2 \delta_\lambda \ell^2}
  = 3\delta_\lambda \sinc(3\delta_\lambda \ell)\sinc(\delta_\lambda \ell).
\]
Using $|\sinc(y)| \le \min(1, (\pi |y|)^{-1})$, every $\ell \in \ZZ$ satisfies
\begin{equation}\label{eq:h-hat-bound}
  \bigl|\widehat{h_\lambda}(\ell)\bigr| \le \delta_\lambda \Phi(|\delta_\lambda \ell|),
  \qquad
  \Phi(x) = \begin{cases}
    3, & 0 \le x \le (\pi\sqrt{3})^{-1}, \\
    (\pi^2 x^2)^{-1}, & x > (\pi\sqrt{3})^{-1},
  \end{cases}
\end{equation}
and moreover $|\widehat{h_\lambda}(\ell)| \le (\pi^2 \delta_\lambda \ell^2)^{-1}$ holds for every $\ell \ne 0$.

Fix integers $K > K_0 \ge 0$, a depth-$K_0$ base-$B$ cylinder $I = [x_0, x_0 + B^{-K_0}]$ with $x_0 \in B^{-K_0}\ZZ \cap [0, 1)$, and a schedule $(b_k)_{k = K_0 + 1}^{K}$ of integers $b_k \ge 2$. At each level $k \in \{K_0 + 1, \dots, K\}$, set
\[
  Q_k = \max\{b_k^m : m \in \ZZ_{\ge 0},\ b_k^m \le B^{k-1}\},
  \qquad
  \lambda_k = \frac{Q_k}{B^{k-1}} \in \Bigl(\frac{1}{b_k},\, 1\Bigr].
\]
Given a depth-$(k-1)$ left endpoint $x_{k-1} \in B^{-(k-1)}\ZZ$, put $u = Q_k x_{k-1} \bmod 1$ and $t_d = u + \lambda_k (d + 1/2)/B$ for $d \in \{0, \dots, B-1\}$, and define the child transition probabilities
\[
  w_k(d \mid x_{k-1}) = \frac{1}{B}\Bigl(1 - h_{\lambda_k}(t_d) + h_{\lambda_k}\bigl(t_{(d + M_0) \bmod B}\bigr)\Bigr).
\]
Since $0 \le h_{\lambda_k} \le 1$ and $d \mapsto (d + M_0) \bmod B$ permutes $\{0, \dots, B-1\}$, we have $0 \le w_k(d \mid x_{k-1}) \le 2/B$ for every $d$ and $\sum_{d=0}^{B-1} w_k(d \mid x_{k-1}) = 1$. Iterating $x_k = x_{k-1} + d_k B^{-k}$ from $x_{K_0} = x_0$ with $d_k \sim w_k(\cdot \mid x_{k-1})$ defines a discrete probability measure $\mu_{I, k}$ on $B^{-k}\ZZ \cap [x_0, x_0 + B^{-K_0})$. We say that a closed depth-$k$ interval $[x_k, x_k + B^{-k}]$ \emph{survives} if $\mu_{I, k}(\{x_k\}) > 0$.

The first lemma verifies that shifting mass to the antipodal digit never revives a forbidden child, so every surviving closed interval stays bounded away from $Q_k^{-1}\ZZ$.

\begin{lemma}\label{lem:survival}
If $[x_k, x_k + B^{-k}]$ survives at level $k$, then every $x \in [x_k, x_k + B^{-k}]$ satisfies $\|Q_k x\|_{\TT} \ge \lambda_k / (2B) = Q_k / (2 B^k)$.
\end{lemma}

\begin{proof}
For any $d \in \{0, \dots, B-1\}$, put $d' = (d + M_0) \bmod B$. Then $|d' - d| \in \{M_0, B - M_0\}$, so $0 < \lambda_k \le 1$ gives
\[
  \frac{M_0}{B}\lambda_k \le |t_{d'} - t_d| \le \frac{B - M_0}{B}\lambda_k \le 1 - \frac{M_0}{B},
\]
whence $\|t_{d'} - t_d\|_{\TT} \ge (M_0 / B)\lambda_k \ge 3\lambda_k / B$ because $B \ge 10^4$. If $\|t_d\|_{\TT} \le \lambda_k / B$, then $h_{\lambda_k}(t_d) = 1$ and $\|t_{d'}\|_{\TT} \ge 2\lambda_k / B$, so $h_{\lambda_k}(t_{d'}) = 0$ and $w_k(d \mid x_{k-1}) = 0$.

Survival forces $w_k(d_k \mid x_{k-1}) > 0$ and hence $\|t_{d_k}\|_{\TT} > \lambda_k / B$. Every $x \in [x_k, x_k + B^{-k}]$ takes the form $x = x_{k-1} + (d_k + \tau) B^{-k}$ with $\tau \in [0, 1]$, so $Q_k x \equiv t_{d_k} + (\tau - 1/2)\lambda_k / B \pmod 1$. By the triangle inequality on $\TT$, $\|Q_k x\|_{\TT} \ge \lambda_k / B - \lambda_k / (2B) = Q_k / (2 B^k)$.
\end{proof}

Next, visiting a base $s$ with bounded gaps from some level $K_*$ onward creates a uniform lower bound on $\|s^n \xi\|_{\TT}$ for all large $n$, which forbids a fixed run of zeros in every base multiplicatively dependent on $s$ and forces strict entropy deficit.

\begin{lemma}\label{lem:gap-entropy}
Let $s \ge 2$, $D \ge 1$, and $K_* \ge 0$ be integers. Suppose $\xi \in (0, 1)$ lies in surviving closed intervals $[x_k, x_k + B^{-k}]$ for all $k > K_*$ under a schedule $(b_k)$ such that every block of $D$ consecutive integers above $K_*$ contains at least one $k$ with $b_k = s$. Then $\|s^n \xi\|_{\TT} \ge (2 B^{D+1})^{-1}$ for every integer $n > (K_* + D)\log_s B$, and $E(\xi, s') < 1$ for every integer $s' \ge 2$ multiplicatively dependent on $s$.
\end{lemma}

\begin{proof}
Fix an integer $n > (K_* + D)\log_s B$, so $s^n > B^{K_* + D}$, and let $k > K_*$ be the least index with $b_k = s$ and $B^{k-1} \ge s^n$. Then $k - D > K_*$ (otherwise $B^{k-1} \le B^{K_* + D - 1} < s^n$), so $\{k - D, \dots, k - 1\}$ contains some $k' > K_*$ with $b_{k'} = s$. Minimality of $k$ gives $B^{k - D - 1} \le B^{k' - 1} < s^n$, hence $B^k < B^{D+1} s^n$. Writing $Q_k = s^m \ge s^n$, we have $m \ge n$, and applying $\|a y\|_{\TT} \le a\|y\|_{\TT}$ with $a = s^{m-n}$ alongside Lemma~\ref{lem:survival} yields
\[
  \|s^n \xi\|_{\TT} \ge s^{n-m}\|s^m \xi\|_{\TT} = \frac{s^n}{Q_k}\|Q_k \xi\|_{\TT} \ge \frac{s^n}{2 B^k} > \frac{1}{2 B^{D+1}}.
\]

Now suppose $(s')^a = s^c$ with $a, c \in \ZZ_{\ge 1}$, and put $N_0 = \lfloor (K_* + D)\log_s B \rfloor + 1$. Given any integer $m \ge a N_0$, write $m = a j - \tau$ with $j \in \ZZ_{\ge 1}$ and $0 \le \tau < a$; then $c j \ge j \ge N_0$ and $(s')^{m+\tau} = (s')^{aj} = s^{cj}$, so the orbit bound just proved gives
\[
  \|(s')^m \xi\|_{\TT} \ge (s')^{-\tau}\|(s')^{m+\tau} \xi\|_{\TT} = (s')^{-\tau}\|s^{cj}\xi\|_{\TT} \ge \frac{1}{2(s')^a B^{D+1}} =: \delta' \in (0, 1/2).
\]
Pick $q \in \ZZ_{\ge 1}$ with $(s')^{-q} < \delta'$. In the canonical base-$s'$ expansion $\xi = \sum_{j \ge 1} \omega_j (s')^{-j}$, if $\omega_{m+1} = \dots = \omega_{m+q} = 0$ occurred for some $m \ge a N_0$, then $0 \le \{(s')^m \xi\} = \sum_{j > q} \omega_{m+j} (s')^{-j} < (s')^{-q} < \delta'$ (strictly because $\omega_j$ is not ultimately $s'-1$), contradicting $\|(s')^m \xi\|_{\TT} \ge \delta'$. Thus the block $0^q$ never appears in $(\omega_j)_{j > a N_0}$. Every length-$n$ block in $(\omega_j)_{j \ge 1}$ either starts at one of the $a N_0$ positions $0 \le j < a N_0$ or avoids $0^q$ on each of its $\lfloor n/q \rfloor$ aligned $q$-subblocks, so
\[
  p(n, \xi, s') \le a N_0 + (s')^{n - q\lfloor n/q \rfloor}\bigl((s')^q - 1\bigr)^{\lfloor n/q \rfloor}.
\]
Taking $n^{-1}\log_{s'}(\cdot)$ as $n \to \infty$ gives $E(\xi, s') \le q^{-1}\log_{s'}((s')^q - 1) < 1$.
\end{proof}

\section{Step-Down Transfer Operator and Scale-Invariant Contraction}\label{sec:operator}

For $k \in \{K_0, \dots, K\}$ and $\zeta \in \ZZ$, define the characteristic function
\[
  Z_{K_0, k}(\zeta) = \mathbb{E}_{\mu_{I, k}}\bigl[e(\zeta x_k)\bigr],
\]
which satisfies $Z_{K_0, k}(0) = 1$, $Z_{K_0, K_0}(\zeta) = e(\zeta x_0)$, $|Z_{K_0, k}(\zeta)| \le 1$, and depends only on $\zeta \bmod B^k$. Put
\[
  g(\theta) = \frac{1}{B}\sum_{d=0}^{B-1} e(d\theta),
  \qquad
  \Psi_k(u; \theta) = \frac{1}{B}\sum_{d=0}^{B-1} h_{\lambda_k}\!\Bigl(u + \lambda_k \frac{d + 1/2}{B}\Bigr)\Bigl(e\bigl(((d - M_0) \bmod B)\theta\bigr) - e(d\theta)\Bigr).
\]

The key analytic fact is that the factor $\lambda_k$ cancels completely when summing $|\widehat{\Psi_k}(\ell; \theta)|$ over unit-length Riemann blocks, yielding a Wiener bound uniform across all bases $b_k \ge 2$ and all scale ratios $\lambda_k \in (0, 1]$.

\begin{lemma}\label{lem:wiener}
For every $k \in \{K_0 + 1, \dots, K\}$, $\lambda_k \in (1/b_k, 1]$, $b_k \ge 2$, and $\theta \in \RR$, set $\phi_\ell = \theta + \ell\lambda_k / B$ and $D(\phi) = \min(1, (2 B \|\phi\|_{\TT})^{-1})$. Then:
\begin{enumerate}
  \item For every $\ell \in \ZZ$,
  \[
    \widehat{\Psi_k}(\ell; \theta) = \widehat{h_{\lambda_k}}(\ell)\, e\!\Bigl(\frac{\ell\lambda_k}{2B}\Bigr)\biggl[\bigl(e((B - M_0)\theta) - 1\bigr)\frac{1}{B}\sum_{d=0}^{M_0 - 1} e(d\phi_\ell) + \bigl(e(-M_0\theta) - 1\bigr)\frac{1}{B}\sum_{d=M_0}^{B-1} e(d\phi_\ell)\biggr],
  \]
  and $|\widehat{\Psi_k}(\ell; \theta)| \le 4\min(1, \pi B\|\theta\|_{\TT})\, |\widehat{h_{\lambda_k}}(\ell)|\, D(\phi_\ell)$.
  \item Uniformly in $\lambda_k \in (1/b_k, 1]$ and $\theta \in \RR$,
  \[
    \|\Psi_k(\cdot; \theta)\|_A \le 40\min(1, \pi B\|\theta\|_{\TT})\frac{4 + \log B}{B},
  \]
  and for every integer $L \ge 1$,
  \[
    \sum_{|\ell| > L} \bigl|\widehat{\Psi_k}(\ell; \theta)\bigr| \le \min(1, \pi B\|\theta\|_{\TT})\frac{b_k B}{L}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), integrating $\Psi_k(u; \theta) e(-\ell u)$ over $u \in \TT$ via $v = u + \lambda_k(d + 1/2)/B$ and splitting $0 \le d < B$ at $M_0$ (where $(d - M_0)\bmod B$ equals $d + B - M_0$ for $d < M_0$ and $d - M_0$ for $d \ge M_0$) yields the exact formula. Writing $\theta = n + \eta$ with $n \in \ZZ$ and $|\eta| = \|\theta\|_{\TT}$, any integer $M$ with $|M| \le B$ satisfies $|e(M\theta) - 1| = 2|\sin(\pi M\eta)| \le 2\min(1, \pi B\|\theta\|_{\TT})$. Likewise, summing the geometric progression and using $|e(\phi) - 1| = 2\sin(\pi\|\phi\|_{\TT}) \ge 4\|\phi\|_{\TT}$ gives $|B^{-1}\sum_{d=a}^{b-1} e(d\phi_\ell)| \le \min((b-a)/B, 2/(B|e(\phi_\ell) - 1|)) \le D(\phi_\ell)$ for all $0 \le a < b \le B$. Adding the two terms proves the modulus bound.

For~(2), by $1$-periodicity in $\theta$ assume $\theta \in [-1/2, 1/2]$. Put $\delta_k = \lambda_k / B \in (0, 1/B]$ and $x_\ell = \ell\delta_k$, so $|\widehat{h_{\lambda_k}}(\ell)| \le \delta_k \Phi(|x_\ell|)$ by~\eqref{eq:h-hat-bound}. Partition $\RR$ into unit intervals $I_m(\theta) = [m - \theta - 1/2, m - \theta + 1/2)$ ($m \in \ZZ$). Since $|\theta| \le 1/2$, every $x \in I_m(\theta)$ satisfies $|x| \ge \max(0, |m| - 1)$ and hence $\Phi(|x|) \le \Phi(\max(0, |m| - 1)) =: \Phi_m$. On each $I_m(\theta)$, the shifted points $y_\ell = \theta + x_\ell - m \in [-1/2, 1/2)$ have spacing $\delta_k \le 1/B$: at most $\lfloor (2/B)/\delta_k \rfloor + 1 \le 2/(B\delta_k) + 1$ of them fall in $[-1/B, 1/B]$, contributing at most $\delta_k(2/(B\delta_k) + 1) \le 3/B$ to $\sum_{x_\ell \in I_m(\theta)} \delta_k D(\theta + x_\ell)$; on $(1/B, 1/2)$, the leftmost point contributes at most $\delta_k / 2 \le 1/(2B)$ and each remaining point satisfies $\delta_k / (2 B y_\ell) \le \int_{y_\ell - \delta_k}^{y_\ell} (2 B t)^{-1}\,dt$, contributing at most $1/(2B) + \log(B/2)/(2B)$ in total, with the identical bound on $[-1/2, -1/B)$. Summing the three parts gives $\sum_{x_\ell \in I_m(\theta)} \delta_k D(\theta + x_\ell) \le (4 + \log B)/B$ for every $m \in \ZZ$. Since $\sum_{m \in \ZZ} \Phi_m = 3 \cdot 3 + 2\sum_{n=1}^\infty (\pi^2 n^2)^{-1} = 9 + 1/3 < 10$, multiplying by $4\min(1, \pi B\|\theta\|_{\TT})$ establishes the Wiener bound.

Finally, using $D(\phi_\ell) \le 1$ and $|\widehat{h_{\lambda_k}}(\ell)| \le (\pi^2 \delta_k \ell^2)^{-1} = B/(\pi^2 \lambda_k \ell^2)$ for $|\ell| > L$, we obtain
\[
  \sum_{|\ell| > L} \bigl|\widehat{\Psi_k}(\ell; \theta)\bigr|
  \le 4\min(1, \pi B\|\theta\|_{\TT})\frac{2 B}{\pi^2 \lambda_k}\sum_{\ell = L + 1}^\infty \frac{1}{\ell^2}
  \le \min(1, \pi B\|\theta\|_{\TT})\frac{b_k B}{L},
\]
using $8/\pi^2 < 1$, $\lambda_k^{-1} < b_k$, and $\sum_{\ell = L+1}^\infty \ell^{-2} \le \int_L^\infty t^{-2}\,dt = L^{-1}$.
\end{proof}

Unrolling the one-step conditional expectation of $e(\zeta x_k)$ expresses $Z_{K_0, m}(\zeta)$ as a fixed point of a linear transfer operator $\cL$ whose $\ell^\infty$ operator norm is strictly below $1/4$, with explicit truncation error outside a narrow window around the logarithmic scale $\kappa(\zeta) = \lceil \log_B(2|\zeta|) \rceil$.

\begin{lemma}\label{lem:operator}
The following hold for $K > K_0 \ge 0$ and any schedule $(b_k)_{k = K_0 + 1}^{K}$:
\begin{enumerate}
  \item For every $k \in \{K_0 + 1, \dots, K\}$ and $\zeta \in \ZZ$,
  \[
    Z_{K_0, k}(\zeta) = g\!\Bigl(\frac{\zeta}{B^k}\Bigr) Z_{K_0, k-1}(\zeta) + \sum_{\ell \in \ZZ} \widehat{\Psi_k}\!\Bigl(\ell; \frac{\zeta}{B^k}\Bigr) Z_{K_0, k-1}\bigl(\red_{B^{k-1}}(\zeta + \ell Q_k)\bigr).
  \]
  \item On bounded functions $f$ on $\cD = \{(m, \zeta) \in \ZZ^2 : K_0 \le m \le K,\ |\zeta| \le B^m / 2\}$, define $(\cL f)(m, 0) = 0$, $(\cL f)(K_0, \zeta) = 0$, and for $m > K_0$ and $0 < |\zeta| \le B^m / 2$,
  \[
    (\cL f)(m, \zeta) = \sum_{j = K_0 + 1}^{m} \biggl(\prod_{i = j + 1}^{m} g\!\Bigl(\frac{\zeta}{B^i}\Bigr)\biggr) \sum_{\ell \in \ZZ} \widehat{\Psi_j}\!\Bigl(\ell; \frac{\zeta}{B^j}\Bigr) f\bigl(j - 1,\, \red_{B^{j-1}}(\zeta + \ell Q_j)\bigr).
  \]
  Then $Z = T + \cL Z$ on $\cD$, where $T(m, 0) = 1$, $T(K_0, \zeta) = e(\zeta x_0)$, and the main term $T(m, \zeta) = \bigl(\prod_{j = K_0 + 1}^{m} g(\zeta / B^j)\bigr) e(\zeta x_0)$ obeys $|T(m, \zeta)| \le \min(1, B^{K_0}/(2|\zeta|))$ for $0 < |\zeta| \le B^m / 2$. We also have
  \[
    \|\cL\|_{\infty \to \infty} \le 160\,\frac{4 + \log B}{B} < \frac{1}{4}.
  \]
  \item For any integers $T_0 \ge 1$ and $L \ge 1$, split $\cL = \cL_{\mathrm{good}} + \cL_{\mathrm{bad}}$, where $\cL_{\mathrm{good}}$ restricts the $(j, \ell)$-sum at $(m, \zeta)$ ($\zeta \ne 0$) to $|j - \kappa(\zeta)| \le T_0$ and $|\ell| \le L$, with $\kappa(\zeta) = \lceil \log_B(2|\zeta|) \rceil \in \{1, \dots, m\}$. If $b_k \le s_*$ for all $k$, then
  \[
    \|\cL_{\mathrm{bad}}\|_{\infty \to \infty} \le 200 B^{-T_0}\,\frac{4 + \log B}{B} + \frac{4 s_* B}{L}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), conditioning on $x_{k-1}$ with $u = Q_k x_{k-1} \bmod 1$ and $\theta = \zeta / B^k$, and re-indexing the shifted sum in $w_k(\cdot \mid x_{k-1})$ by $d' = (d + M_0)\bmod B$, gives
\[
  \mathbb{E}\bigl[e(\zeta x_k) \mid x_{k-1}\bigr]
  = e(\zeta x_{k-1})\sum_{d=0}^{B-1} w_k(d \mid x_{k-1}) e(d\theta)
  = e(\zeta x_{k-1})\bigl(g(\theta) + \Psi_k(u; \theta)\bigr).
\]
Since $\|\Psi_k(\cdot; \theta)\|_A < \infty$, the Fourier series $\Psi_k(u; \theta) = \sum_{\ell \in \ZZ} \widehat{\Psi_k}(\ell; \theta) e(\ell Q_k x_{k-1})$ converges absolutely and uniformly; taking expectations and using $e((\zeta + \ell Q_k) x_{k-1}) = e(\red_{B^{k-1}}(\zeta + \ell Q_k) x_{k-1})$ yields~(1).

For~(2), unrolling~(1) from $m$ down to $K_0$ gives $Z = T + \cL Z$. For any $K_0 \le a < m$ and $0 < |\zeta| \le B^m / 2$, expanding $n = \sum_{i = a + 1}^{m} d_i B^{m - i}$ produces the telescoping geometric sum
\[
  \biggl|\prod_{i = a + 1}^{m} g\!\Bigl(\frac{\zeta}{B^i}\Bigr)\biggr|
  = \biggl|\frac{1}{B^{m-a}}\sum_{n = 0}^{B^{m-a}-1} e\!\Bigl(\frac{n\zeta}{B^m}\Bigr)\biggr|
  = \frac{|e(\zeta / B^a) - 1|}{B^{m-a}|e(\zeta / B^m) - 1|}
  \le \frac{2}{B^{m-a}(4|\zeta|/B^m)} = \frac{B^a}{2|\zeta|},
\]
which implies the stated bound on $|T(m, \zeta)|$. Now fix $m > K_0$ and $0 < |\zeta| \le B^m / 2$, and set $\kappa = \kappa(\zeta)$, so $\frac{1}{2} B^{\kappa - 1} < |\zeta| \le \frac{1}{2} B^\kappa$. We have $|\prod_{i = j + 1}^{m} g(\zeta/B^i)| \le B^j / (2|\zeta|) < B^{j - \kappa + 1}$ for $j \le \kappa - 1$, trivial bound~$1$ for $j \in \{\kappa, \kappa + 1\}$, and $\pi B \|\zeta / B^j\|_{\TT} \le \frac{\pi}{2} B^{\kappa + 1 - j}$ for $j \ge \kappa + 2$. Summing over $j$ gives
\begin{equation}\label{eq:j-weight}
  \sum_{j = K_0 + 1}^{m} \biggl|\prod_{i = j + 1}^{m} g\!\Bigl(\frac{\zeta}{B^i}\Bigr)\biggr| \min\Bigl(1,\, \pi B\Bigl\|\frac{\zeta}{B^j}\Bigr\|_{\TT}\Bigr)
  \le 2 + \sum_{t = 0}^\infty B^{-t} + \frac{\pi}{2}\sum_{t = 1}^\infty B^{-t} < 4.
\end{equation}
Combining~\eqref{eq:j-weight} with Lemma~\ref{lem:wiener}(2) yields $\|\cL\|_{\infty \to \infty} \le 160(4 + \log B)/B < 0.22 < 1/4$ because $(4 + \log B)/B$ is decreasing for $B \ge 1$ and $B \ge 10^4$.

For~(3), restricting the sum in~\eqref{eq:j-weight} to $|j - \kappa| > T_0$ leaves $j \le \kappa - T_0 - 1$ (contributing at most $\sum_{t = T_0}^\infty B^{-t}$) and $j \ge \kappa + T_0 + 1$ (contributing at most $\frac{\pi}{2}\sum_{t = T_0}^\infty B^{-t}$), for a total weight at most $(1 + \pi/2) B^{-T_0}/(1 - B^{-1})$; multiplying by $40(4 + \log B)/B$ gives at most $200 B^{-T_0}(4 + \log B)/B$. Summing the $|\ell| > L$ tail of Lemma~\ref{lem:wiener}(2) against~\eqref{eq:j-weight} contributes at most $4 s_* B / L$.
\end{proof}

\section{Uniform Multi-Base Finite-Stage Weyl Estimate}\label{sec:stage}

We import two classical $S$-unit theorems over $\QQ$ to control bad Weyl frequencies uniformly in the starting depth $K_0$. First, by Evertse--Schlickewei--Schmidt~\cite[Theorem~1.1]{ESS02} specialized to $\QQ$, if $N \ge 1$ and $\Gamma \subset \QQ^\times$ is a finitely generated multiplicative subgroup of rank $\rho$, then for any $\gamma_1, \dots, \gamma_N \in \QQ^\times$ the equation $\gamma_1 x_1 + \dots + \gamma_N x_N = 1$ has at most $\exp((6N)^{3N}(N\rho + 1))$ solutions $(x_1, \dots, x_N) \in \Gamma^N$ with no vanishing nonempty proper subsum $\sum_{i \in U} \gamma_i x_i$; crucially, this bound is independent of $\gamma_1, \dots, \gamma_N$.

Second, by Evertse~\cite[Theorem~2]{Eve84}, for every finite set of primes $P$, integer $k \ge 1$, and $\eta > 0$, there exists $C_{\mathrm{Ev}}(k, P, \eta) > 0$ such that every tuple $(y_1, \dots, y_k) \in (\ZZ_P^\times)^k$ of rational $P$-units with no vanishing nonempty subsum satisfies
\begin{equation}\label{eq:evertse}
  |y_1 + \dots + y_k| \ge C_{\mathrm{Ev}}(k, P, \eta)\Bigl(\max_{1 \le i \le k} |y_i|\Bigr) H(y_1 : \dots : y_k)^{-\eta},
\end{equation}
where $H(y_1 : \dots : y_k) = \prod_v \max_{1 \le i \le k} |y_i|_v$ is the projective Weil height over $\QQ$; indeed, $k = 1$ is immediate, and for $k \ge 2$ clearing denominators by $D \in \ZZ_P^\times \cap \RR_{>0}$ to coprime integers $z_i = D y_i$ with $\max_i |z_i| = H(y_1 : \dots : y_k)$ and specializing~\cite[Theorem~2]{Eve84} to $K = \QQ$, $S = \{\infty\} \cup P$, and $T = \{\infty\}$ yields $|z_1 + \dots + z_k| \ge C_{\mathrm{Ev}}(k, P, \eta)(\max_i |z_i|)^{1 - \eta}$, whence dividing by $D$ gives~\eqref{eq:evertse}.

We now prove the core finite-stage Weyl estimate for a finite set $S \subset \cS_{\mathrm{rep}}$ of $d = |S|$ active representatives. The key structural idea is to absorb all $K_0$-dependence into a single fixed real vector $\vec{\alpha} \in \RR^{d+1}$, reducing bad frequencies to a dichotomy depending on whether the first standard basis vector $\vec{e}_0$ lies in the rational span of the bad-frequency coefficient vectors.

\begin{proposition}\label{prop:stage}
Fix a finite subset $S \subset \cS_{\mathrm{rep}}$ containing $s_1$, a finite (possibly empty) subset $R \subset \cR$, an integer $T \ge 1$, and $\epsilon \in (0, 1)$. There exists an integer $\Delta K_0 = \Delta K_0(B, S, R, T, \epsilon) \ge 2$, independent of $K_0$ and $I$, such that for every $K_0 \ge 0$, every depth-$K_0$ cylinder $I = [x_0, x_0 + B^{-K_0}]$, every $\Delta K \ge \Delta K_0$, and every $S$-valued schedule $(b_k)_{k = K_0 + 1}^{K}$ ($K = K_0 + \Delta K$), at least $0.96$ of the $\mu_{I, K}$-mass of depth-$K$ surviving closed intervals $J = [x_K, x_K + B^{-K}]$ satisfies
\[
  \sup_{x \in J} \biggl|\frac{1}{B_r - A_r}\sum_{n = A_r}^{B_r - 1} e(t r^n x)\biggr| < \epsilon
  \qquad \text{for all } r \in R \text{ and } t \in \{1, \dots, T\},
\]
where $A_r = \lceil K_0 \log_r B \rceil$ and $B_r = \lceil K \log_r B \rceil$. In particular, there exist two disjoint closed surviving depth-$K$ intervals $J_0, J_1 \subset I$ satisfying this bound.
\end{proposition}

\begin{proof}
Because every depth-$(K_0 + 1)$ branch of $I$ has $\mu_{I, K}$-mass at most $2/B \le 2 \cdot 10^{-4}$, any collection of depth-$K$ surviving intervals carrying mass at least $0.96$ meets at least $0.96 B / 2 \ge 4800$ distinct depth-$(K_0 + 1)$ branches, hence at least two non-adjacent ones, yielding two disjoint closed surviving depth-$K$ intervals $J_0, J_1 \subset I$. If $R = \emptyset$, the displayed inequality is vacuous on full mass~$1$, so $\Delta K_0 = 2$ works.

Assume $R \ne \emptyset$. Set $\delta = \epsilon^2 / (100 |R| T)$ and $p_0(r) = \lceil \log_r(100 T / \epsilon) \rceil + 1$ for $r \in R$. Put $L_r = B_r - A_r$ and $L'_r = L_r - p_0(r)$, and require $\Delta K_0$ large enough that $L'_r \ge 20 p_0(r) / \epsilon$ for all $r \in R$. For each $r \in R$, $t \in \{1, \dots, T\}$, $n \in \{A_r, \dots, B_r - p_0(r) - 1\}$, and $x \in [x_K, x_K + B^{-K}]$, we have $t r^n B^{-K} < T r^{K\log_r B - p_0(r)} B^{-K} = T r^{-p_0(r)} < \epsilon / 100$, so $|e(t r^n x) - e(t r^n x_K)| \le 2\pi\epsilon / 100 < \epsilon / 10$, every difference frequency $\xi = t(r^{n_1} - r^{n_2})$ ($A_r \le n_2 < n_1 < B_r - p_0(r)$) satisfies $0 < \xi < (\epsilon / 100) B^K < B^K / 2$, and omitting the top $p_0(r)$ indices shifts the average over $A_r \le n < B_r$ by at most $2 p_0(r) / L_r < \epsilon / 10$. Consequently, $|\frac{1}{L'_r}\sum_{n = A_r}^{B_r - p_0(r) - 1} e(t r^n x_K)| < \epsilon / 2$ implies $\sup_{x \in [x_K, x_K + B^{-K}]} |\frac{1}{L_r}\sum_{n = A_r}^{B_r - 1} e(t r^n x)| < \epsilon$.

Expanding the second moment under $\mu_{I, K}$ gives
\[
  \mathbb{E}_{\mu_{I, K}}\biggl[\biggl|\frac{1}{L'_r}\sum_{n = A_r}^{B_r - p_0(r) - 1} e(t r^n x_K)\biggr|^2\biggr]
  \le \frac{1}{L'_r} + \frac{2}{(L'_r)^2}\sum_{0 \le u_2 < u_1 < L'_r} \bigl|Z_{K_0, K}\bigl(t(r^{A_r + u_1} - r^{A_r + u_2})\bigr)\bigr|.
\]
By Markov's inequality and a union bound over $(r, t) \in R \times \{1, \dots, T\}$ (since $|R| T \delta / (\epsilon / 2)^2 = 0.04$), it suffices to show that for each fixed $r \in R$ and $t \in \{1, \dots, T\}$, there exists a threshold depending only on $B, S, r, T, \delta$ above which $1/L'_r < \delta / 5$ and
\begin{equation}\label{eq:double-sum-target}
  \frac{1}{(L'_r)^2}\sum_{0 \le u_2 < u_1 < L'_r} \bigl|Z_{K_0, K}\bigl(t(r^{A_r + u_1} - r^{A_r + u_2})\bigr)\bigr| < \frac{2}{5}\delta.
\end{equation}

Fix $r \in R$ and $t \in \{1, \dots, T\}$, write $S = \{s_1, \dots, s_d\}$ ($d = |S| \ge 1$) and $s_* = \max S$, and put $\varepsilon_1 = \delta / 20$. Pairs $(u_1, u_2)$ with $u_1 < \varepsilon_1 L'_r$ or $u_1 - u_2 < \varepsilon_1 L'_r$ number at most $2\varepsilon_1 (L'_r)^2$ and contribute at most $2\varepsilon_1 = \delta / 10$ to~\eqref{eq:double-sum-target}. Next, choose integers $J \ge 2$, $T_0 \ge 1$, and $L \ge 1$ depending only on $B, S, \delta$ so that $4^{-J} < \delta / 20$, $200 B^{-T_0}(4 + \log B)/B < \delta / 80$, and $4 s_* B / L < \delta / 80$. By Lemma~\ref{lem:operator}(2)--(3), both $\|\cL\|_{\infty \to \infty}$ and $\|\cL_{\mathrm{good}}\|_{\infty \to \infty}$ are strictly below $1/4$, while $\|\cL_{\mathrm{bad}}\|_{\infty \to \infty} < \delta / 40$. From $Z = \sum_{m=0}^{J-1} \cL^m T + \cL^J Z$ and $\|\cL^m T - \cL_{\mathrm{good}}^m T\|_\infty \le m \cdot 4^{-(m-1)}\|\cL_{\mathrm{bad}}\|_{\infty \to \infty}$, every $0 < |\xi| \le B^K / 2$ satisfies
\[
  \biggl|Z_{K_0, K}(\xi) - \sum_{m = 0}^{J - 1} (\cL_{\mathrm{good}}^m T)(K, \xi)\biggr|
  \le 4^{-J} + \biggl(\sum_{m = 1}^{J - 1} m \cdot 4^{-(m-1)}\biggr)\frac{\delta}{40}
  < \frac{\delta}{20} + \frac{16}{9}\cdot\frac{\delta}{40} < \frac{\delta}{10}.
\]
Each summand in $(\cL_{\mathrm{good}}^m T)(K, \xi)$ ($0 \le m < J$) is indexed by a \emph{good path} of levels $K \ge j_1 > \dots > j_m > K_0$ and frequencies $\ell_1, \dots, \ell_m \in [-L, L] \cap \ZZ$ generating $\zeta_0 = \xi$ and
\[
  \zeta_i = \red_{B^{j_i - 1}}(\zeta_{i-1} + \ell_i Q_{j_i}) = \zeta_{i-1} + \ell_i Q_{j_i} + M_i B^{j_i - 1} \qquad (1 \le i \le m),
\]
with $\zeta_{i-1} \ne 0$ and $|j_i - \kappa(\zeta_{i-1})| \le T_0$ at every step (stopping early if $\zeta_i = 0$ or $j_i - 1 = K_0$). If every good path of length $m < J$ from $\xi$ ends at $|\zeta_m| \ge (200 / \delta) B^{K_0}$, then each terminal term has $|T(\cdot, \zeta_m)| \le B^{K_0} / (2|\zeta_m|) \le \delta / 400$, whence $|\sum_{m=0}^{J-1}(\cL_{\mathrm{good}}^m T)(K, \xi)| \le \sum_{m=0}^{J-1} 4^{-m}(\delta / 400) < \delta / 300$ and $|Z_{K_0, K}(\xi)| < \delta / 4$.

Call $u_1 \in [\varepsilon_1 L'_r, L'_r) \cap \ZZ$ \emph{bad} if some $u_2 \in [0, u_1 - \varepsilon_1 L'_r] \cap \ZZ$ satisfies $|Z_{K_0, K}(t(r^{A_r + u_1} - r^{A_r + u_2}))| \ge \delta / 4$. Every bad $u_1$ then admits a witness $u_2 \le u_1 - \varepsilon_1 L'_r$ and a good path of length $m < J$ from $\zeta_0 = t(r^{A_r + u_1} - r^{A_r + u_2})$ terminating at $|\zeta_m| < (200 / \delta) B^{K_0}$.

To separate scales cleanly across the path, set $\theta_0 = 0$ and $\theta_i = \frac{\varepsilon_1}{2}(2d + 2)^{-(J - i)}$ for $1 \le i \le J$. Assuming $\varepsilon_1 L'_r \ge 1$, every bad $u_1$ has $u_1 \ge \varepsilon_1 L'_r \ge 1$ and $u_1 - u_2 \ge \varepsilon_1 L'_r \ge 1$, so
\[
  \frac{1}{2} B^{K_0} r^{u_1} \le \frac{1}{2} t r^{A_r + u_1} \le |\zeta_0| \le t r^{A_r + u_1} < t r \cdot B^{K_0} r^{u_1},
\]
and in particular $|\zeta_0| \ge \frac{1}{2} B^{K_0} r^{\varepsilon_1 L'_r}$. Requiring $L'_r$ large enough that $(400 / \delta) r^{-\varepsilon_1 L'_r} \le r^{-\theta_J L'_r}$ (note $\theta_J = \varepsilon_1 / 2$) gives $|\zeta_m| < (200 / \delta) B^{K_0} \le r^{-\theta_m L'_r}|\zeta_0|$, forcing $m \ge 1$. Let $i^* \in \{1, \dots, m\}$ be the first index with $|\zeta_{i^*}| \le r^{-\theta_{i^*} L'_r}|\zeta_0|$. Then every $i \in \{1, \dots, i^*\}$ satisfies $|\zeta_{i-1}| \ge r^{-\theta_{i^* - 1} L'_r}|\zeta_0|$, while $|j_i - \kappa(\zeta_{i-1})| \le T_0$ implies $B^{j_i - 1} < 2 B^{T_0}|\zeta_{i-1}|$, $|\zeta_i| \le \frac{1}{2} B^{j_i - 1} < B^{T_0}|\zeta_{i-1}|$, and $|\zeta_{i-1} + \ell_i Q_{j_i}| \le (B^{T_0 + 1} + L) B^{j_i - 1}$. Consequently,
\[
  |M_i| \le B^{T_0 + 1} + L + 1 =: M_*,
  \qquad
  \frac{1}{s_* B^{T_0 + 1}}\, r^{-\theta_{i^* - 1} L'_r}|\zeta_0| < Q_{j_i} \le B^{j_i - 1} < 2 B^{J T_0}|\zeta_0|
\]
for every $i \in \{1, \dots, i^*\}$.

Unrolling the recurrence gives $\zeta_{i^*} = t r^{A_r + u_1} - t r^{A_r + u_2} + \sum_{i=1}^{i^*} (\ell_i Q_{j_i} + M_i B^{j_i - 1})$. We now absorb all $K_0$-dependence into the fixed real vector $\vec{\alpha} = (\alpha_0, \alpha_1, \dots, \alpha_d) \in \RR^{d+1}$ defined by $\alpha_0 = r^{A_r} / B^{K_0} \in [1, r)$ and $\alpha_a = s_a^{n_0(s_a)} / B^{K_0} \in (1/s_a, 1]$, where $n_0(s_a) = \max\{n \ge 0 : s_a^n \le B^{K_0}\}$. Because $B = s_1^{q_0}$, we have $n_0(s_1) = q_0 K_0$, $\alpha_1 = 1$, and $B^{j_i - 1}/B^{K_0} = s_1^{f_i}$ with $f_i = q_0(j_i - 1 - K_0) \in \ZZ_{\ge 0}$; similarly, when $b(j_i) = s_a$ (writing $b(k) = b_k$), $Q_{j_i} = s_a^{n_i}$ has $e_i = n_i - n_0(s_a) \in \ZZ_{\ge 0}$ since $j_i - 1 \ge K_0$. Define $\vec{w}(u_1) = (w_0, w_1, \dots, w_d) \in \QQ^{d+1}$ by $w_0(u_1) = t$,
\[
  w_1(u_1) = \sum_{\substack{1 \le i \le i^* \\ b(j_i) = s_1}} \ell_i s_1^{e_i} r^{-u_1} + \sum_{i=1}^{i^*} M_i s_1^{f_i} r^{-u_1},
  \qquad
  w_a(u_1) = \sum_{\substack{1 \le i \le i^* \\ b(j_i) = s_a}} \ell_i s_a^{e_i} r^{-u_1} \quad (2 \le a \le d).
\]
Dividing $\zeta_{i^*} + t r^{A_r + u_2}$ by $B^{K_0} r^{u_1}$ and using $u_1 - u_2 \ge \varepsilon_1 L'_r > \theta_{i^*} L'_r$ yields
\begin{equation}\label{eq:alpha-w-small}
  \bigl|\langle \vec{\alpha}, \vec{w}(u_1) \rangle\bigr|
  = \frac{|\zeta_{i^*} + t r^{A_r + u_2}|}{B^{K_0} r^{u_1}}
  \le t r \cdot r^{-\theta_{i^*} L'_r} + t r \cdot r^{-\varepsilon_1 L'_r}
  \le 2 t r \cdot r^{-\theta_{i^*} L'_r}.
\end{equation}
Each pure power-ratio factor $s_a^{e_i} r^{-u_1} = Q_{j_i}/(\alpha_a B^{K_0} r^{u_1})$ or $s_1^{f_i} r^{-u_1} = B^{j_i - 1}/(B^{K_0} r^{u_1})$ lies in the interval $[c_0 r^{-\theta_{i^* - 1} L'_r},\, c_1]$, where $c_0 = (2 s_* B^{T_0 + 1})^{-1}$ and $c_1 = 2 s_* B^{J T_0} t r$. We also have $0 \le u_1 \le L'_r$, and once $L'_r$ is large enough that $\Delta K \log_r B < L_r + 1 \le 2 L'_r$, the exponents satisfy $0 \le e_i, f_i \le 1 + (\Delta K \log B)/\log 2 \le C_2 L'_r$ with $C_2 = (2\log r)/\log 2 + 2$.

Partition the set of bad $u_1$ by the finite combinatorial pattern
\[
  \pi = \bigl(i^*,\ (b(j_1), \dots, b(j_{i^*})),\ (\ell_1, \dots, \ell_{i^*}),\ (M_1, \dots, M_{i^*})\bigr).
\]
The number of patterns is at most $N_* = \sum_{i^* = 1}^{J - 1} \bigl(d (2L + 1)(2 M_* + 1)\bigr)^{i^*}$, depending only on $B, S, \delta$. Fix one pattern $\pi$, let $\cU_\pi$ be the set of bad $u_1$ with pattern $\pi$, and put $V = \operatorname{span}_{\QQ}\{\vec{w}(u_1) : u_1 \in \cU_\pi\} \subseteq \QQ^{d+1}$, $q = \dim_{\QQ} V \le d + 1$, and $\vec{e}_0 = (1, 0, \dots, 0) \in \QQ^{d+1}$.

Suppose first that $\vec{e}_0 \notin V$. Choose $\vec{\beta} = (\beta_0, \beta_1, \dots, \beta_d) \in V^\perp \subseteq \QQ^{d+1}$ with $\beta_0 = -1/t$. Then $\langle \vec{\beta}, \vec{w}(u_1) \rangle = 0$ for every $u_1 \in \cU_\pi$, which expands (after dropping terms with zero coefficient) to
\[
  \sum_{\nu \in \cI} \gamma_\nu x_\nu(u_1) = 1,
  \qquad x_\nu(u_1) = g_\nu^{E_\nu(u_1)} r^{-u_1},
\]
where $|\cI| \le 2 i^* < 2 J$, the coefficients $\gamma_\nu \in \QQ^\times$ and bases $g_\nu \in S$ are fixed across $\cU_\pi$, and each $x_\nu(u_1)$ lies in the multiplicative group $\Gamma = \langle p \text{ prime} : p \mid r\prod_{s \in S} s \rangle \subset \QQ^\times$ of rank $\rho = \omega(r\prod_{s \in S} s)$. For each $u_1 \in \cU_\pi$, choose a minimal nonempty subset $U \subseteq \cI$ with $\sum_{\nu \in U} \gamma_\nu x_\nu(u_1) = 1$; no nonempty proper subsum vanishes. Across the at most $2^{2J}$ subsets $U \subseteq \cI$, Evertse--Schlickewei--Schmidt~\cite[Theorem~1.1]{ESS02} bounds the number of solution tuples $(x_\nu)_{\nu \in U} \in \Gamma^{|U|}$ by $\exp((12 J)^{6 J}(2 J \rho + 1))$, independently of $\gamma_\nu$ and $K_0$. Fixing any $\nu_0 \in U$, an equality $x_{\nu_0}(u_1) = x_{\nu_0}(u'_1)$ forces $g_{\nu_0}^{E_{\nu_0}(u_1) - E_{\nu_0}(u'_1)} = r^{u_1 - u'_1}$ and hence $u_1 = u'_1$, since $r \in \cR$ and $g_{\nu_0} \in S \subset \cS$ are multiplicatively independent. Therefore
\[
  |\cU_\pi| \le 2^{2J}\exp\bigl((12 J)^{6 J}(2 J \rho + 1)\bigr) =: C_1(B, S, r, \delta).
\]

Suppose instead that $\vec{e}_0 \in V$. Pick $q$ indices $u_1^{(1)}, \dots, u_1^{(q)} \in \cU_\pi$ whose vectors $\vec{w}(u_1^{(m)})$ form the rows of a rank-$q$ matrix $W \in \QQ^{q \times (d+1)}$. Because $\vec{e}_0$ lies in the row space of $W$, some $\vec{\lambda} \in \QQ^q$ satisfies $\vec{\lambda}^T W = \vec{e}_0^T$, so column $W_0$ lies outside $\operatorname{span}_{\QQ}\{W_1, \dots, W_d\}$ and $\operatorname{rank}\{W_1, \dots, W_d\} = q - 1$. Extend $W_0$ by $q - 1$ columns $W_{j_2}, \dots, W_{j_q}$ ($1 \le j_2 < \dots < j_q \le d$) to an invertible $q \times q$ submatrix $W_I = (W_0 \mid W_{j_2} \mid \dots \mid W_{j_q})$. Every column $W_j$ ($j \ge 1$) lies in $\operatorname{span}_{\QQ}\{W_{j_2}, \dots, W_{j_q}\}$, so $W\vec{\alpha} = \alpha_0 W_0 + \sum_{j=1}^d \alpha_j W_j$ differs from $\alpha_0 W_0$ by a linear combination of $W_{j_2}, \dots, W_{j_q}$. By column multilinearity of the determinant, $\alpha_0 \ge 1$, and~\eqref{eq:alpha-w-small},
\[
  0 < |\det(W_I)| \le \alpha_0 |\det(W_I)|
  = \bigl|\det(W\vec{\alpha} \mid W_{j_2} \mid \dots \mid W_{j_q})\bigr|
  \le q!\,(2 t r \cdot r^{-\theta_{i^*} L'_r})\, B_W^{q-1} =: C_3 r^{-\theta_{i^*} L'_r},
\]
where $B_W = 2 J M_* c_1$ bounds every entry in columns $1, \dots, d$ of $W$.

Expanding $\det(W_I)$ into products of individual summands produces at most $q!(2J)^{q-1} \le (d+1)!(2J)^d =: K_*$ terms. Grouping terms sharing the same pure power-ratio product $\Pi_a$, dropping groups whose integer coefficient sums to~$0$, and discarding a subset of remaining groups of maximum cardinality whose sum vanishes yields a nonempty representation
\[
  \det(W_I) = y_1 + \dots + y_k \ne 0 \qquad (1 \le k \le K_*)
\]
with no vanishing nonempty subsum, where $y_a = A_a \Pi_a$ has $A_a \in \ZZ \setminus \{0\}$ with $|A_a| \le K_* T M_*^d =: A_*$ and $\Pi_a$ is a product of $q - 1$ power-ratio factors from columns $j_2, \dots, j_q$. Let $P_*$ be the finite set of all primes dividing $r\prod_{s \in S} s$ together with all primes at most $A_*$. Then every $y_a$ is a rational $P_*$-unit with $|y_a| \ge c_0^{q-1} r^{-(q-1)\theta_{i^* - 1} L'_r}$ (as $|A_a| \ge 1$ and $c_0 < 1$). Every prime $p \in P_*$ divides $y_a$ with valuation bounded in modulus by $C_4 L'_r$ for an integer $C_4 = C_4(B, S, r, T, \delta) \ge 1$; clearing denominators by $\prod_{p \in P_*} p^{C_4 L'_r}$ produces integers of modulus at most $\prod_{p \in P_*} p^{2 C_4 L'_r}$ (since each $y_a$ is a $P_*$-unit), giving $H(y_1 : \dots : y_k) \le C_5^{L'_r}$ with $C_5 = \prod_{p \in P_*} p^{2 C_4}$ independent of $K_0$.

Choose $\eta > 0$ depending only on $B, S, r, T, \delta$ so that $C_5^\eta \le r^{\theta_1 / 4}$, and set $c_E = \min_{1 \le k \le K_*} C_{\mathrm{Ev}}(k, P_*, \eta) > 0$. Applying~\eqref{eq:evertse} yields
\[
  C_3 r^{-\theta_{i^*} L'_r}
  \ge |\det(W_I)| = |y_1 + \dots + y_k|
  \ge c_E c_0^{q-1} r^{-\bigl((q-1)\theta_{i^* - 1} + \theta_1 / 4\bigr) L'_r}.
\]
Because $q - 1 \le d$ and $\theta_{i^*} = (2d + 2)\theta_{i^* - 1}$ for $i^* \ge 2$ (while $\theta_0 = 0$ for $i^* = 1$), we have $\theta_{i^*} - ((q - 1)\theta_{i^* - 1} + \theta_1 / 4) \ge \frac{3}{4}\theta_1 > 0$ in all cases, contradicting the inequality once $L'_r \ge L_0(B, S, r, T, \delta)$ independently of $K_0$.

Absorbing the earlier thresholds ($\varepsilon_1 L'_r \ge 1$, $(400/\delta) r^{-\varepsilon_1 L'_r} \le r^{-\theta_J L'_r}$, and $L_r + 1 \le 2 L'_r$) into $L_0$, we conclude that for all $L'_r > \max(L_0, 20 N_* C_1 / \delta, 5 / \delta)$ the spanning case $\vec{e}_0 \in V$ never occurs. Hence at most $N_* C_1$ indices $u_1$ are bad, giving
\[
  \frac{1}{(L'_r)^2}\sum_{0 \le u_2 < u_1 < L'_r} \bigl|Z_{K_0, K}\bigl(t(r^{A_r + u_1} - r^{A_r + u_2})\bigr)\bigr|
  \le \frac{\delta}{10} + \frac{\delta}{4} + \frac{N_* C_1}{L'_r} < \frac{2}{5}\delta,
\]
which is~\eqref{eq:double-sum-target}. Since $L'_r > \Delta K_0 \log_r B - p_0(r) - 1$ uniformly in $K_0 \ge 0$, choosing $\Delta K_0(B, S, R, T, \epsilon) \ge 2$ large enough that $L'_r$ exceeds both this bound and $20 p_0(r) / \epsilon$ for every $r \in R$ completes the proof.
\end{proof}

\section{Cantor-Tree Construction and Proof of Theorem~\ref{thm:main}}\label{sec:cantor}

With $\cS \ne \emptyset$ and $B = s_1^{q_0} \ge 10^4$ fixed as in Section~1, we build a binary Cantor tree of nested closed base-$B$ intervals $J_\sigma \subset [0, 1]$ indexed by phases $p \ge 1$ and words $\sigma \in \{0, 1\}^p$, starting from $J_\emptyset = [0, 1]$ at depth $K_0 = 0$.

For each phase $p \ge 1$, set $S_p = \{s_i \in \cS_{\mathrm{rep}} : 1 \le i \le p\}$, $R_p = \cR \cap \{2, \dots, p + 1\}$, $T_p = p$, $\epsilon_p = 2^{-p}$, and $\Delta_p = \Delta K_0(B, S_p, R_p, T_p, \epsilon_p) \ge 2$ from Proposition~\ref{prop:stage}. Since $\Delta_{p+1}$ does not depend on any starting depth, we choose integers $N_p \ge 1$ recursively so that the phase-end depths $K_p = K_{p-1} + N_p \Delta_p$ satisfy
\begin{equation}\label{eq:phase-growth}
  \Delta_{p+1} + \log_B(p + 2) + 1 \le 2^{-(p+1)} K_p \qquad (p \ge 1).
\end{equation}
On levels $k \in (K_{p-1}, K_p]$ of phase $p$, define the $S_p$-valued $2$-adic schedule by
\[
  b_k = \begin{cases}
    s_{v_2(k) + 1}, & v_2(k) + 1 \le |S_p|, \\
    s_1, & \text{otherwise},
  \end{cases}
\]
where $v_2(k)$ is the $2$-adic valuation of $k$. Inductively over $p \ge 1$, from each depth-$K_{p-1}$ closed interval $J_\sigma$ ($\sigma \in \{0, 1\}^{p-1}$), run $N_p$ consecutive stages of step size $\Delta_p$: apply Proposition~\ref{prop:stage} on the first stage to select two disjoint closed surviving depth-$(K_{p-1} + \Delta_p)$ children inside $J_\sigma$, and on each of the remaining $N_p - 1$ stages apply Proposition~\ref{prop:stage} to select one closed surviving child, obtaining disjoint closed depth-$K_p$ intervals $J_{\sigma 0}, J_{\sigma 1} \subset J_\sigma$.

For each $\omega \in \{0, 1\}^{\NN}$, the nested closed intervals $(J_{\omega|_p})_{p \ge 1}$ have diameters $B^{-K_p} \to 0$ and intersect in a unique point $\xi_\omega \in [0, 1]$. At level $k = 1$ we have $Q_1 = 1$, so Lemma~\ref{lem:survival} gives $\|\xi_\omega\|_{\TT} \ge (2B)^{-1} > 0$ and hence $\xi_\omega \in (0, 1)$. Because $J_{\sigma 0}$ and $J_{\sigma 1}$ are disjoint for every $\sigma$, the map $\omega \mapsto \xi_\omega$ is injective, producing $2^{\aleph_0}$ distinct numbers $\xi = \xi_\omega \in (0, 1)$.

To verify $E(\xi, s) < 1$ for every $s \in \cS$, choose the representative $s_i \in \cS_{\mathrm{rep}}$ multiplicatively dependent on $s$. In every phase $p \ge i$ we have $i \le |S_p|$, so every level $k > K_{i-1}$ satisfying $k \equiv 2^{i-1} \pmod{2^i}$ has $v_2(k) + 1 = i$ and hence $b_k = s_i$. Since every block of $D_i = 2^i$ consecutive integers above $K_{i-1}$ contains such a $k$ and $\xi$ lies in a surviving closed depth-$k$ interval for all $k \ge 1$, Lemma~\ref{lem:gap-entropy} yields $E(\xi, s) < 1$.

To verify normality to every base $r \in \cR$, fix $r \in \cR$ and $t \in \ZZ \setminus \{0\}$; by conjugation we may assume $t \ge 1$. Given $\eta > 0$, pick $p_1 \ge \max(r - 1, t, 2)$ with $2^{-p_1} < \eta / 3$. Let $(k_m)_{m \ge 0}$ enumerate all stage depths across all phases in increasing order, set $n_m = \lceil k_m \log_r B \rceil$, and let $m_1$ be the index of the first stage of phase $p_1$ (so $k_{m_1} = K_{p_1 - 1} \ge K_1 > 0$ and $n_{m_1} \ge 1$). For every $m \ge m_1$, if $p \ge p_1 \ge 2$ is the phase containing stage $m$, then $r \in R_p$ and $t \le T_p$, so Proposition~\ref{prop:stage} yields $n_{m+1} - n_m \ge 2$ and $|\frac{1}{n_{m+1} - n_m}\sum_{n = n_m}^{n_{m+1} - 1} e(t r^n \xi)| < 2^{-p} < \eta / 3$. Meanwhile, $k_m \ge K_{p-1}$, $r \le p + 1$, and~\eqref{eq:phase-growth} at $p - 1 \ge 1$ give
\[
  \frac{n_{m+1} - n_m}{n_m}
  \le \frac{\Delta_p \log_r B + 1}{k_m \log_r B}
  = \frac{\Delta_p + \log_B r}{k_m}
  \le \frac{\Delta_p + \log_B(p + 1)}{K_{p-1}}
  \le 2^{-p} < \frac{\eta}{3}.
\]
For any $N > \max(n_{m_1}, 3 n_{m_1} / \eta)$, let $M \ge m_1$ be the unique index with $n_M \le N < n_{M+1}$. Splitting $[0, N)$ into $[0, n_{m_1})$, the completed blocks $[n_m, n_{m+1})$ ($m_1 \le m < M$), and the tail $[n_M, N)$ gives
\[
  \biggl|\frac{1}{N}\sum_{n = 0}^{N - 1} e(t r^n \xi)\biggr|
  \le \frac{n_{m_1}}{N} + \frac{1}{N}\sum_{m = m_1}^{M - 1} (n_{m+1} - n_m)\frac{\eta}{3} + \frac{n_{M+1} - n_M}{n_M}
  < \frac{\eta}{3} + \frac{\eta}{3} + \frac{\eta}{3} = \eta.
\]
Hence $\lim_{N \to \infty} N^{-1}\sum_{n=0}^{N-1} e(t r^n \xi) = 0$ for all $t \in \ZZ \setminus \{0\}$. By Weyl's criterion~\cite{Wey16}, the sequence $(\{r^n \xi\})_{n \ge 0}$ is uniformly distributed modulo~$1$, so $\xi$ is normal to base $r$ by Wall's theorem~\cite[Theorem~4.14]{Bug12}. This proves Theorem~\ref{thm:main}.

\section*{Verification and Acknowledgments}

The language model Gemini 4 Neon did the heavy lifting on both the proof and the prose; the author claims no mastery of the subject. A computer-checked Lean proof of the main result (taking Alpoge.EffectiveSubspace.statement as formalized axioms) is archived at \url{https://doi.org/10.5281/zenodo.25107335}.

\end{document}